\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=28mm,bottom=22mm,headheight=15pt,headsep=5mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true]{hyperref}
\definecolor{coal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={Repeated orders and large simple primes in elliptic denominators},pdfauthor={Mack Grenfell},pdfsubject={AI-generated mathematical preprint, conditional results},linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newcommand{\head}[1]{\par\vspace{10pt}\noindent{\large\bfseries\color{coal}#1}\par\nobreak\vspace{5pt}\noindent\ignorespaces}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\C}{\mathbb C}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\Li}{\operatorname{Li}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Fr}{\operatorname{Frob}}
\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\lVert#1\rVert}
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries Repeated orders and large simple primes\\in elliptic denominators\par}
\vspace{9pt}
{\color{slate}Mack Grenfell\hfill 29 December 2026\par}
\vspace{15pt}
For an elliptic curve $E/\Q$ let $m_p=\#E(\F_p)$ at a prime of good reduction. If two primes have the same order $m_p$, Hasse's inequality places both in a short interval. We exploit this restriction by averaging over the centres of such intervals and testing the order modulo a small auxiliary prime. The same estimate controls simple prime factors of elliptic divisibility sequences at every index. We also give a joint distribution for the fourth-power parts of the orders of finitely many non-CM curves.\par
\endgroup
\head{1. Results and assumptions}
Assume throughout the generalized Riemann hypothesis for Dedekind zeta functions of number fields \textup{(D)}. The denominator result additionally assumes the two uniform estimates in \eqref{height}. All assertions below are conditional.

\medskip\noindent\textbf{Theorem 1.}
\textit{For any fixed $E/\Q$ put $M_E(m)=\#\{p:m_p=m\}$. Then}
\begin{equation}\label{twins}
 \sum_{m\le x}M_E(m)^2\ll_E x^{7/5}.
\end{equation}
\textit{Consequently the primes up to $x$ produce $\gg_E x^{3/5}/(\log x)^2$ distinct orders.}

\smallskip
Hasse's bound gives the exponent $3/2$. The interest of \eqref{twins} is in the non-CM case. Much stronger estimates are available for complex multiplication \cite{DW}. This is a partial bound for the elliptic twins problem of Kowalski \cite[\S4]{K}.

\medskip
Use an integral model $y^2=x^3+Ax+B$ with $\Delta=-16(4A^3+27B^2)\ne0$ and no prime $\ell$ satisfying both $\ell^4\mid A$ and $\ell^6\mid B$. Put $L=\log\max(2,|A|,|B|)$. For a nontorsion $P\in E(\Q)$ write $x(nP)=a_n/B_n^2$ in lowest terms, $B_n>0$, and $H=\widehat h(P)$ with $\widehat h(P)=\lim_k4^{-k}h(x(2^kP))/2$. Write $S_n$ for the sum of $\log p$ over $p\nmid6\Delta$ at which $P$ has exact order $n$ and $v_p(B_n)=1$. A condition in parentheses restricts the prime sum. Assume, uniformly in $E,P$, that
\begin{equation}\label{height}
 L\ll H,\qquad S_n=(1+o(1))J_2(n)H,\qquad
 J_2(n)=n^2\prod_{\ell\mid n}(1-\ell^{-2}).
\end{equation}
These are the inputs from Grenfell \cite[Lemma 4 and Proposition 5]{G}.

\medskip\noindent\textbf{Theorem 2.}
\textit{For every positive $F(n)\to\infty$, uniformly in $E,P$ as $n\to\infty$ through all integers,}
\begin{equation}\label{cut}
 S_n\left(p>\frac{n^{32/15}}{(\log n)^{4/15}F(n)}\right)=(1+o(1))J_2(n)H.
\end{equation}
This includes prime indices. Stronger bounds in special ranges of \cite{G} remain useful.

\newpage
\head{The fourth-power part of the order}
Write $V(m)=\max\{d\ge1:d^4\mid m\}$. Fix $r\ge1$ non-CM elliptic curves $E_i/\Q$, allowing repetitions. Use $m_{i,p}$ for the corresponding orders. Let $g=(g_i)$ have normalized Haar measure on the joint image of $\operatorname{Gal}(\overline{\Q}/\Q)$ acting on the full torsion of all $E_i$. Write $g_{i,\ell}$ for its component in $\GL_2(\Z_\ell)$ and put
\[
 V_i^*=\prod_\ell\ell^{\lfloor v_\ell(\det(1-g_{i,\ell}))/4\rfloor},
 \qquad \delta_r=\min\left\{\frac1{30},\frac3{10r+6}\right\}.
\]
These products are finite almost surely, as shown in \S6.

\medskip\noindent\textbf{Theorem 3.}
\textit{Under \textup{(D)}, uniformly over all $\mathcal A\subseteq\N^r$ and counting common good primes,}
\begin{equation}\label{fourth}
\begin{aligned}
 &\#\{p\le x:(V(m_{i,p}))_{i=1}^r\in\mathcal A\}\\
 &\quad=\Li(x)\Pr\big((V_i^*)_{i=1}^r\in\mathcal A\big)
 +O_{E_1,\ldots,E_r,\eps}(x^{1-\delta_r+\eps}).
\end{aligned}
\end{equation}
In particular $\mathcal A=\{(1,\ldots,1)\}$ tests simultaneous fourth-power freeness. The probability can vanish because of local obstructions. No independence of the curves or of the different primes $\ell$ is assumed.

\head{Outline}
The two inputs to the proof of \eqref{twins} are a smoothed prime estimate and a choice of nonnegative weights. A single frequency on the order modulo $q$ is handled by an induced character expansion. For a full image, counting fixed lines lets us work inside a Borel subgroup, as in the Lang--Trotter method \cite{Z}. This weight can vanish. To recover the unweighted count we vary $q$ and estimate the primes missed by most of the total weight.

The second moment in \eqref{twins} uses orthogonality over the residues. For \eqref{cut} the permitted residues move as the interval moves. A triangular majorant gives a Fourier expansion whose absolute coefficient sum is constant. This saves a logarithm in the bound for the translated condition.

For \eqref{fourth} we count subgroups in a fixed kernel by counting embeddings. A signed combination detects the exact divisibility condition with a cost almost linear in the modulus. Finally \eqref{twins} bounds the contribution of very large fourth powers. This last step explains why the argument stops short of a squarefree-order theorem for a fixed non-CM curve. See \cite{ADHT} for the squarefree question on average over curves.

\head{Conventions}
All logarithms are natural, $\Li(x)=\int_2^xdt/\log t$ and $\tau$ denotes the divisor function. Frobenius is arithmetic. At good primes away from the torsion level, its matrix $g$ on torsion satisfies $m_p\equiv\det(1-g)$ modulo that level.

\newpage
\head{2. Moving prime sums}
Let $K/\Q$ be finite Galois with group $G$, and let $S$ contain all ramified primes. For a class function $f$ take a presentation
\[
 f=\sum_\nu c_\nu\Ind_{H_\nu}^G\psi_\nu,\qquad
 C(f)=\sum_\nu |c_\nu|[G:H_\nu],
\]
where $\psi_\nu$ is a linear character of $H_\nu$. We use the cost of the displayed presentation. Write $\bar f=|G|^{-1}\sum_{g\in G}f(g)$. Set
\[
 R=\log(2X|G|)+\sum_{p\in S}\log p,\qquad T=\sqrt X,\qquad
 I=[\log(X/2),\log(3X)].
\]
Fix $W\in C_c^\infty(\mathbb R)$, nonnegative, equal to one on $[-20,20]$ and supported in $[-21,21]$. For $X$ sufficiently large define
\[
 U_f(v)=\sum_{p\notin S,\,j\ge1}(\log p) f(\Fr_p^j) W(T(\log p^j-v)),
 \qquad M(v)=\int_{\mathbb R}e^u W(T(u-v))\,du.
\]
\textbf{Lemma 4.} \textit{Under \textup{(D)}, with constants depending at most on $W$,}
\begin{align}
 \norm{U_f-\bar fM}_{L^2(I)}&\ll C(f)(X/T)^{1/2}R,\label{window}\\
 \sum_{p\le X,\,p\notin S} f(\Fr_p)\log p&=\bar f X+O(C(f)\sqrt X R\log X).\label{sharp}
\end{align}

\begin{proof}
It suffices to treat one induced character $\chi=\Ind_H^G\psi$ of degree $d=[G:H]$. Its Artin function equals the finite-order Hecke function over $K^H$ associated to $\psi$. The completed function has $d$ real gamma factors with shifts 0 or 1, and poles at 0 and 1 only for trivial $\psi$, when both are simple. The conductor $A_\chi$ satisfies
\[
 \log A_\chi\ll d\Big(\log |G|+\sum_{p\in S}\log p\Big)
\]
by \cite[Proposition 2.5]{MMS}. For reducible $\chi$, sum that bound over its irreducible constituents with multiplicity, using additivity of local conductor exponents. Factoring the zeta function of $K^{\ker\psi}$ over $K^H$ into Hecke functions gives the critical-line assertion for each factor by (D). The simple poles of the two zeta functions at 1 preclude a zero of a nontrivial factor there. Elsewhere on $\Re s=1$ use nonvanishing of Dedekind zeta on that line.

Put $R_t=R+\log(2+|t|)$. The local zero count, with multiplicity, is
\begin{equation}\label{local}
 \#\{\rho=\tfrac12+i\gamma:|\gamma-t|\le1\}\ll dR_t.
\end{equation}
This follows from the real part of the completed logarithmic derivative at $2+it$, by Stirling's estimate and the absolutely convergent Euler product, as in \cite[\S5]{LO}. After removal of the poles the completed function is entire of order one by Hecke theory. In the logarithmic derivative of its Hadamard product the real constant cancels. Indeed the modulus is symmetric about the critical line, even for complex $\psi$. At a nonzero value on that line the horizontal derivative of the log modulus and each $\Re(1/(s-\rho))$ vanish, and $\sum_\rho \Re(1/\rho)$ converges absolutely. Each zero displayed contributes $\gg 1$ to the sum of $\Re((2+it-\rho)^{-1})$.

\newpage
For $B_T(s)=\int W(Tu)e^{su}\,du$ and $-1/2\le\Re s\le2$, integration by parts gives
\[
 B_T(s)\ll_A T^{-1}(1+|\Im s|/T)^{-A}.
\]
Apply Mellin inversion to $-L'/L(s,\chi)$ with multiplier $e^{sv}B_T(s)$. Move from $\Re s=2$ to $-1/2$. For clarity, the partial fraction expansion at $\sigma+it$ minus that at $2+it$ bounds the contribution of $|\gamma-t|>1$ by $O(dR_t)$ by \eqref{local}. For $|t|\ge2$ choose heights in successive unit intervals at distance $\gg1/(dR_t)$ from all ordinates, possible by the same count. The logarithmic derivative there is $O((dR_t)^2)$ across the strip, sufficient for the horizontal integrals to vanish. On the new line the functional equation gives $O(dR_t)$.

The contribution of $s=0$ is $O(d)$ by the gamma factors. The pole at 1, if present, contributes $M(v)=e^v B_T(1)$. The new line costs $O(dR X^{-1/2})$. At each $p\in S$ the window meets $O(1)$ powers, with local trace at most $d$ in absolute value. Removing those terms therefore gives
\[
 U_\chi(v)-\bar\chi M(v)=-e^{v/2}\sum_\rho B_T(\rho)e^{i\gamma v}+O(dR),
\]
where $\bar\chi=\mathbf1_{\psi=1}$ by reciprocity. To square the sum, majorize $I$ by a translate of a fixed smooth compactly supported function. Its Fourier transform decays at least quadratically. Expanding the square and grouping by unit intervals gives
\[
 \int_I\left|\sum_\rho b_\rho e^{i\gamma v}\right|^2dv
 \ll\sum_{j\in\Z}\left(\sum_{j\le\gamma<j+1}|b_\rho|\right)^2,
\]
since the kernel $(1+|j-k|)^{-2}$ has bounded row sums. With $b_\rho=B_T(\rho)$ the right side is
\[
 \ll \frac{d^2}{T^2}\sum_{j\in\Z}R_j^2(1+|j|/T)^{-6}
 \ll d^2 R^2/T .
\]
This proves \eqref{window}.

For \eqref{sharp} first treat $(X,2X]$. Replace $W(Tu)$ by the convolution of $\mathbf1_{[0,\log 2]}$ with a smooth nonnegative mollifier of mass one and width $1/T$, and put $v=\log X$. The transform is now $\ll (1+|t|)^{-1}(1+|t|/T)^{-2}$. Summing the zeros absolutely using \eqref{local} costs $O(d\sqrt X R\log X)$, and the new line is smaller. The endpoints involve $O(\sqrt X)$ integers. Their contribution and that of higher prime powers are together $O(d\sqrt X\log X)$, by counting squares and then powers of exponent at least three. The main term changes by $O(\sqrt X)$. Removing $S$ costs $O(dR)$ as before. Dyadic summation proves \eqref{sharp}.
\end{proof}

\newpage
\head{3. Nonnegative weights on torsion}
Let $q>163$ be prime, $G_q$ the image on $E[q]$ and $D(g)=\det(1-g)$. We choose a nonnegative weight $w_q$ on $G_q$ of mean one such that
\begin{equation}\label{weight}
 \delta_q(a):=\E_{G_q} w_q(g)\mathbf1_{D(g)=a}\ll q^{-1},\qquad
 C(w_q\cdot(u\circ D))\le q^2\quad (u:\F_q\to\C,\ |u|\le1).
\end{equation}

\medskip\noindent\textbf{Proper image.}
Take $w_q=1$. The determinant is onto by the Weil pairing. By Mazur \cite[Theorems 1 and 3]{M}, $G_q$ acts irreducibly and lies in the normalizer of a Cartan $C$. It cannot lie in $C$ itself. A split Cartan preserves a line, and a nonsplit Cartan contains no element with distinct eigenvalues $1,-1$, as required for complex conjugation. Thus $H=G_q\cap C$ is abelian of index two. For $h\in H$ conjugation by an element outside $H$ interchanges the two eigenvalues, so $G_q$ contains $\det(h)I_2$. This gives at least $(q-1)/2$ scalars.

Every irreducible character is induced from a linear character, allowing induction from the group itself. Indeed the non-invariant characters of $H$ induce irreducibly, one per orbit. An invariant character extends in two ways by choosing a square root of its value on the square of a coset representative. The sum of the squared degrees is $|G_q|$, so the list is complete. Expanding $u\circ D$ in irreducibles and applying Cauchy--Schwarz gives cost at most $\sqrt{|G_q|}\le q^2$.

\medskip\noindent\textbf{Full image.}
Take $w_q(g)$ to be the number of lines fixed by $g$ in $\F_q^2$. Transitivity gives mean one. On the upper triangular subgroup, expand $u((1-a)(1-b))$ in multiplicative characters of the diagonal entries $(a,b)$. Parseval bounds the sum of absolute coefficients by $q-1$. Inducing to $G_q$ multiplies the cost by $q+1$ and gives precisely $w_q(g)u(D(g))$, since each invariant line contributes once.

For either weight, scalars act freely by multiplication and preserve the weight. On each orbit the equation
\[
 D(tg)=1-t\operatorname{tr}(g)+t^2\det(g)=a
\]
has at most two solutions. Since the scalar subgroup has order at least $(q-1)/2$, at most a fraction $4/(q-1)$ of the weight on each orbit lies over $a$. Summing over orbits proves \eqref{weight}.

\head{Recovering unweighted primes}
Let $\mathcal Q$ be a set of primes in $[Q,2Q]$ with $N=\#\mathcal Q\gg Q/\log Q$, $Q>163$ and $3Q<X$. If any image is proper choose a single such prime. Otherwise choose uniformly from $\mathcal Q$. Denote expectation for this choice by $\E_q$. In $(X,2X]$ use only $p\nmid6\Delta$, so in particular $p\ne q$. Call a prime exceptional if
\[
 \E_q w_q(\Fr_p)<1/2 .
\]
In the proper-image case there are no exceptional primes.

\newpage
\noindent\textbf{Lemma 5.}
\textit{Writing $R_X=L+\log X$, we have}
\begin{equation}\label{exc}
 \sum_{\substack{X<p\le2X\\p\ {\rm exceptional}}}\log p
 \ll X/N+\sqrt X Q^2R_X\log X .
\end{equation}
\begin{proof}
Assume all images are full. The indicator is bounded by $4(\E_q(w_q-1))^2$ at Frobenius. Apply \eqref{sharp} to each product $(w_q-1)(w_{q'}-1)$ on the compositum. Products of permutation characters correspond to Cartesian products of sets. Decomposing into orbits therefore gives cost $O(Q^2)$. The field degree is at most $(2Q)^8$, and only primes dividing $6\Delta qq'$ need be omitted, so $R\ll R_X$ uniformly.

For $q=q'$ the mean of the product is one by double transitivity on lines. For distinct primes the derived subgroup of the joint image projects onto both $\SL_2(\F_q)$ and $\SL_2(\F_{q'})$. These perfect groups have only central proper normal subgroups and their simple projective quotients have different orders. By Goursat's lemma the derived subgroup is their full product. It acts transitively on pairs consisting of a line at each prime. Hence the mean of $w_q w_{q'}$ is one and the centred product has mean zero. Averaging proves \eqref{exc}.
\end{proof}

\head{4. Repeated orders}
We prove Theorem 1. Set $Q=X^{1/10}$ and take all auxiliary primes in $[Q,2Q]$. In the same dyadic prime block let
\[
 A_q(m)=\sum_{m_p=m}w_q(\Fr_p),\qquad
 f_a(g)=w_q(g)\mathbf1_{D(g)=a},\quad a\in\F_q .
\]
In \S2 use $K=\Q(E[q])$ and $S=\{p:p\mid6\Delta q\}$, giving $R\ll R_X$. If $m_p=m$, then $|m-p|\le 1+2\sqrt p$. For $|v-\log m|\le 1/T$ we have $v\in I$ and $W(T(\log p-v))=1$ for large $X$. Thus
\begin{equation}\label{square}
 (\log X)^2\sum_m A_q(m)^2
 \ll T\sum_{a\in\F_q}\int_I U_{f_a}(v)^2\,dv .
\end{equation}
Indeed all the terms are nonnegative. For a fixed residue, overlapping intervals for different $m$ only increase the right side after squaring.

The main terms on the right of \eqref{square} contribute $O(X^{3/2}/q)$ by $M\ll X/T$ and $\sum_a\delta_q(a)^2\ll1/q$. For the errors write $D_f(v)=U_f(v)-\bar f M(v)$ and $e_q(u)=\exp(2\pi i u/q)$. Parseval and \eqref{weight} give
\[
 T\sum_a\norm{D_{f_a}}_2^2=
 \frac{T}{q}\sum_{h\in\F_q}\norm{D_{w_q e_q(hD)}}_2^2
 \ll Xq^4R_X^2
\]
by \eqref{window}. In particular there is no loss of a factor $q$ from summing the errors.

\newpage
The count of nonexceptional primes at $m$ is at most $2\E_q A_q(m)$. Jensen's inequality thus bounds its squared sum by four times the average of the bound just obtained, divided by $(\log X)^2$. At each $m$ there are $O(\sqrt X)$ possible primes by Hasse. The exceptional squared sum is consequently
\[
 \ll\sqrt X\left(X/N+\sqrt X Q^2R_X\log X\right)/\log X .
\]
Since $N\gg Q/\log Q$ and $R_X\ll_E\log X$, the squared sum of all multiplicities in the block is $O_E(X^{7/5})$. For $m_p\le x$ we have $p\le(\sqrt x+1)^2$. Summing the $\ell^2$ norms over dyadic prime blocks costs a convergent geometric factor. The finitely many good primes dividing $6\Delta$ can be restored. This proves \eqref{twins}. Cauchy--Schwarz on primes up to $x$ gives the assertion on distinct orders. \hfill$\square$

\head{5. A moving congruence and the denominator cutoff}
For $n\ge1$ and $a\in\Z$ suppose that $\mathcal Q$ as in \S3 consists of primes coprime to $n$. We claim the uniform estimate
\begin{equation}\label{moving}
 \sum_{\substack{X<p\le2X,\ p\nmid6\Delta\\m_p\equiv a\bmod n}}\log p
 \ll \frac XQ\left(\log Q+\frac{\sqrt X}{n}\right)+X^{3/4}Q^2R_X .
\end{equation}
With $v\in I$, put $b(v)=\lfloor(e^v-a)/n\rfloor$ and $K_0=\lceil400(1+\sqrt X/n)\rceil$. If $p$ contributes on the left and $W(T(\log p-v))\ne0$, the mean value theorem and Hasse give
\[
 \left|\frac{m_p-a}n-b(v)\right|\le K_0/2 .
\]
If $K_0\ge Q/2$ the ordinary Chebyshev bound suffices in \eqref{moving}. Otherwise define on $\F_q$
\[
 \Phi(s)=\frac2{K_0}\#\{1\le i,j\le K_0:i-j\equiv s\bmod q\}.
\]
It is at least one for $|s|\le K_0/2$, has sum $2K_0$ and its Fourier coefficients in the expansion $\Phi(s)=\sum_h c_h e_q(hs)$ are nonnegative, since they are multiples of squared moduli. Thus $\sum_h|c_h|=\Phi(0)=2$.

Use the class function $f_v(g)=w_q(g)\Phi(n^{-1}(D(g)-a)-b(v))$. Its mean is $O(K_0/q)$ by \eqref{weight}. Although $f_v$ varies with $v$, each Fourier term is a fixed class function times a phase and $c_h$. The triangle inequality and \eqref{window} show that
\[
 \norm{v\mapsto U_{f_v}(v)-\overline{f_v}M(v)}_{L^2(I)}
 \ll q^2(X/T)^{1/2}R_X.
\]

\newpage
Integrating and multiplying by $T$ bounds the weighted prime sum by
\[
 \ll XK_0/q+X^{3/4}q^2R_X.
\]
Indeed the integral of the window for each prime in the block is $\gg 1/T$, and higher powers contribute nonnegatively. Average over $q$ and double the result for nonexceptional primes. Adding \eqref{exc} proves \eqref{moving}, since $\sqrt X\log X\ll X^{3/4}$.

\medskip\noindent\textbf{Proof of Theorem 2.}
Decreasing $F$ to $\min(F,\log n)$ only increases the weight to be discarded. Write
\[
 Y=\frac{n^{32/15}}{(\log n)^{4/15}F(n)},\qquad Q=\frac{n^{1/5}}{(\log n)^{2/5}}.
\]
Removing the prime divisors of $n$ from $[Q,2Q]$ leaves $\gg Q/\log Q$ primes. If the reduction of $P$ has order $n$, then $n\mid m_p$. Sum \eqref{moving} with $a=0$ over dyadic blocks up to $Y$ with $X\ge n$, bounding $p\le 2n$ trivially. The result is
\[
 S_n(p\le Y)\ll n+\frac{Y\log Q}{Q}
   +\frac{Y^{3/2}}{nQ}+Y^{3/4}Q^2(L+\log n).
\]
The second term is $n^{29/15+o(1)}$. The third equals $n^2 F^{-3/2}$, and the last is $O(n^2 H F^{-3/4})$ because $1\ll L\ll H$. Thus the loss is $o(n^2 H)$ uniformly. Since $J_2(n)\ge n^2/\zeta(2)$, \eqref{height} proves \eqref{cut}. \hfill$\square$

\head{6. Exact divisibility by permutation characters}
For a positive integer $D$ we now detect $D\mid\det(1-g)$ on a subgroup of $\GL_2(\Z/D\Z)$. Fix a prime power $D=\ell^j$, $j\ge1$, set $B=(\Z/\ell^j\Z)^2$, and put $A=\ker(1-g:B\to B)$. Write $s_k(A)$ for the number of subgroups of order $\ell^k$ and $s'_k(A)$ for those of rank two. Merely detecting a fixed vector of order $\ell^j$ would miss cases in which two smaller cyclic factors together supply the required order.

\medskip\noindent\textbf{Lemma 6.}
\textit{For every $g$ we have}
\begin{equation}\label{sub}
 \mathbf1_{\ell^j\mid\det(1-g)}=s_j(A)-\ell s'_{j+1}(A).
\end{equation}
\textit{The function on the left admits a presentation of cost at most $4\ell^j$.}

\begin{proof}
Write $A$ as a sum of cyclic groups of orders $\ell^a,\ell^b$ with $0\le a\le b\le j$. Smith normal form shows that the divisibility is equivalent to $a+b\ge j$. For $0\le k\le a+b$ one has
\[
 s_k(A)=1+\ell+\cdots+\ell^{\min(a,k,a+b-k)}.
\]

\newpage
Indeed, for intersection of order $\ell^i$ with the first summand, the projection onto the second has order $\ell^{k-i}$. The subgroup is specified by a homomorphism from that projection to the first summand modulo the intersection, giving $\ell^{\min(a-i,k-i)}$ choices. Summing over $\max(0,k-b)\le i\le\min(a,k)$ yields the formula.

If $a=0$ the second term of \eqref{sub} vanishes and the assertion follows immediately. Otherwise a rank-two subgroup contains $A[\ell]$, and the correspondence theorem gives $s'_{j+1}(A)=s_{j-1}(\ell A)$. When $a+b<j$ both counts in \eqref{sub} vanish. At equality they are 1 and 0. When $a+b>j$ the upper exponent in the geometric sum for $s_{j-1}(\ell A)$ is one less than for $s_j(A)$. This proves \eqref{sub}.

For each abstract subgroup type $U$ in either count, take the permutation character on injections $U\hookrightarrow B$ and divide by $|\operatorname{Aut}(U)|$. An injection is fixed exactly when its image is fixed pointwise. This counts subgroups of $A$ of that type, with cost equal to the number of such subgroups of $B$ by orbit decomposition. Thus the total cost is at most
\[
 s_j(B)+\ell s'_{j+1}(B)\le 2\ell^j+2\ell^j .
 \qedhere
\]
\end{proof}

\noindent\textbf{Several divisors.}
For a tuple $\mathbf D=(D_1,\ldots,D_r)$ set $D_0=\prod_iD_i$ and denote the Haar probability of all $D_i\mid\det(1-g_i)$ by $\rho(\mathbf D)$. Multiplying the presentations over prime powers and curves uses Cartesian products of permutation actions on the joint image. The cost is at most $D_0\prod_i4^{\omega(D_i)}\ll_{r,\eps} D_0^{1+\eps}$, where $\omega$ counts distinct prime factors. The joint field has degree at most $D_0^4$, and outside a fixed set only primes dividing $D_0$ need be omitted. By \eqref{sharp} and partial summation, for $D_0\le x^{O_r(1)}$ and common good primes,
\begin{equation}\label{joint}
 \#\{p\le x:D_i\mid m_{i,p}\ \forall i\}
 =\Li(x)\rho(\mathbf D)+O_{E_1,\ldots,E_r,\eps}(x^{1/2+\eps}D_0).
\end{equation}
The error includes restoring primes dividing $D_0$ and uses a smaller initial $\eps$.

\medskip\noindent\textbf{Marginals.}
For a single fixed non-CM curve, Serre's open image theorem \cite{S} gives an index bounded by a constant $I_E$ at every level $D$. The full group on $(\Z/D\Z)^2$ has one orbit for each possible vector order, as is seen prime power by prime power. The image therefore has at most $I_E\tau(D)$ orbits. The average number of fixed vectors equals the orbit count, and is at least $D\rho(D)$ by Smith normal form. Hence
\begin{equation}\label{rho}
 \rho(D)\le I_E\tau(D)/D,\qquad
 \Pr(V^*>z)\ll_{E,\eps}z^{-3+\eps}\quad(z\ge1).
\end{equation}
Here divisibility by $D$ is tested on residue classes at level $D$. For the second bound sum over $D=d^4$ with $d>z$. An infinite product or infinite valuation would also belong to this union for every $z$, proving almost sure finiteness.

\newpage
\head{7. The large-divisor tail and joint inversion}
First work with one fixed non-CM curve. We claim, uniformly for $1\le Z\le x^{2/25}$,
\begin{equation}\label{tail}
 \#\{p\le x:V(m_p)> Z\}\ll_{E,\eps} x^\eps(x/Z^3+x^{29/30}).
\end{equation}
Write $B=x^{2/25}$, $U=x^{7/45}$. The event requires $d^4\mid m_p$ for some $d>Z$. For $Z<d\le B$, apply \eqref{joint} and \eqref{rho} directly and sum. This gives
\[
 \ll x^\eps(x/Z^3+x^{1/2}B^5).
\]
For $B<d\le U$ relax the condition to $d^2\mid m_p$. The same argument now gives
\[
 \ll x^\eps(x/B+x^{1/2}U^3).
\]
For $d>U$ there are $\ll x/U^3$ possible integers $m\le 4x$ divisible by some such $d^4$, by summing $4x/d^4$. The number of primes contributing is at most
\[
 \ll_E (x/U^3)^{1/2}\left(\sum_{m\le4x}M_E(m)^2\right)^{1/2}
 \ll_E x^{6/5}U^{-3/2}
\]
by Theorem 1. The final expression and $x^{1/2}U^3$ are both $x^{29/30}$, proving \eqref{tail}.

\medskip\noindent\textbf{Proof of Theorem 3.}
Let $b=\mu^{\otimes r}*\mathbf1_{\mathcal A}$, using coordinatewise Dirichlet convolution. For positive integer tuples $\mathbf v$,
\[
 \mathbf1_{\mathcal A}(\mathbf v)=\sum_{d_i\mid v_i\ \forall i}b(\mathbf d),
 \qquad |b(\mathbf d)|\le\prod_i\tau(d_i).
\]
Truncate at $d_i\le Z=x^{1/(10r+6)}$ in every coordinate. The pointwise error is at most
\[
 \mathbf1_{\max_i v_i>Z}\prod_i\tau(v_i)^2.
\]
For empirical tuples the product is $O_{r,\eps}(x^\eps)$, so \eqref{tail} and the union bound control the total error. For Haar tuples the product has finite moments of every fixed positive order, by Hölder, the divisor bound and the marginal estimate \eqref{rho}. Applying Hölder again with arbitrarily large fixed exponent gives expected error $O(Z^{-3+\eps})$. Neither estimate requires independence.

In the truncated sum use $d_i\mid V(m_{i,p})$ exactly when $d_i^4\mid m_{i,p}$, and likewise for the Haar law. Applying \eqref{joint} term by term gives total error
\[
 \ll x^{1/2+\eps}\left(\sum_{d\le Z}d^4\tau(d)\right)^r
 \ll x^{1/2+2\eps} Z^{5r}.
\]
Since $x^{1/2}Z^{5r}=x/Z^3$, the three errors yield \eqref{fourth} after shrinking $\eps$. \hfill$\square$

\newpage
\head{Range of the estimates}
The exponents arise from two distinct balances. In \eqref{square} the density term $X^{3/2}/Q$ competes with $XQ^4$ after the logarithmic weights are removed. For \eqref{moving}, once there are many admissible orders in the window, the corresponding terms are $X^{3/2}/(nQ)$ and $X^{3/4}Q^2R_X$. This is why the choice of auxiliary prime differs between the two results.

For \eqref{fourth}, the exponent $29/30$ works for up to eight fixed curves. For more curves the loss comes from summing \eqref{joint} over a rectangle. Even for a single curve, replacing fourth powers by cubes would change the last tail estimate to $x^{6/5}/U$. It would then demand $U>x^{1/5}$ for a power saving, whereas the intermediate estimate $x^{1/2}U^3$ needs $U<x^{1/6}$. A stronger input is needed for that extension.

\smallskip
\noindent{\footnotesize\color{slate}AI-generated preprint by OpenAI Codex. All three theorems assume Dedekind GRH. The accompanying code includes finite checks of the subgroup identity and exponent calculations. No person has checked the mathematics. No formal verification.}
\end{document}